\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.02in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,65,98}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Polynomial-size private simultaneous messages from local PIR queries},
  pdfauthor={Luojian Wei},pdfsubject={Perfect PSM for arbitrary Boolean functions},
  pdfkeywords={private simultaneous messages, randomized encoding, private information retrieval}]{hyperref}
\usepackage{fancyhdr}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F_2}
\newcommand{\hd}{\operatorname{hd}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\coeff}[2]{[#1^{#2}]}
\newcommand{\paperTitle}{Polynomial-size private simultaneous messages\\from local PIR queries}
\title{\vspace{-2.1em}\bfseries\Large\paperTitle}
\author{Luojian Wei\thanks{OpenAI Codex (GPT-6) discovered the polynomial-size PSM construction
and developed the proofs. Luojian Wei posed the problem and reviewed the statements of both
main Lean theorems against the intended model. See the verification note at the end.}}
\date{4 January 2027 \quad{\small\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
We construct a private simultaneous messages (PSM) protocol with perfect
correctness and privacy for every Boolean function on \(m\) bits. The
senders communicate a total of \(C=O(m^{39}(\log m)^{32})\) bits and
share \(C-1\) independent uniform bits. The bound holds for every
partition of the input, including one sender per bit. This answers
the polynomial communication question of Ball, Podolskii and Prior.
For each input, the random tapes correspond bijectively to all transcripts
decoding to the correct output. We apply Bogner's two-server private
information retrieval protocol twice. Switching the inner query in
the forward direction lets each sender generate its share of a uniform
transcript prefix. We then combine the shifted decoding weights into
a single list. A private inner product completes the protocol for two
senders. Interpolation and private lookup handle arbitrary partitions.
Local computation is unrestricted.
\end{abstract}

\section{Introduction}

Alice and Bob each hold an \(n\)-bit string. They share secret random
bits and each sends one message to a referee. All three know a Boolean
function \(f\). The referee must recover \(f(x_A,x_B)\) exactly, and
any two inputs giving the same output must induce the same joint
distribution of messages. Feige, Kilian and Naor~\cite{FKN} introduced
this model. Ishai and Kushilevitz~\cite{IK} named it \emph{private
simultaneous messages} (PSM) and extended it to many senders.

We ask how short the messages can be when \(f\) is an arbitrary truth
table. Write \(m\) for the \emph{total} input length. The most demanding
partition assigns one bit to each sender, since a sender with several
bits can concatenate the messages for those bits. For this partition,
Ball, Podolskii and Prior~\cite[Theorems~1 and~12]{BPP} obtained
\(m^{O(\log m)}\) bounds on communication and randomness. They asked
whether polynomial communication suffices~\cite[Section~1.4]{BPP}.
We obtain polynomial bounds for both resources.

\begin{theorem}\label{thm:main}
For each \(m\ge 2\), each public \(f:\F^m\to\F\), and each partition
of the coordinates among \(p\) senders, \(1\le p\le m\), there is a
perfect PSM protocol with fixed total message length
\(C=O(m^{39}(\log m)^{32})\) and \(C-1\) independent uniform shared bits.
For every input, encoding is a bijection from the tape space onto the
decoder fiber of its output. Both decoder fibers have size \(2^{C-1}\).
\end{theorem}

For two \(n\)-bit inputs take \(m=2n\). A fixed zero bit handles \(m=1\).
The protocol can depend arbitrarily on \(f\). We measure communication
and randomness, allowing unrestricted local computation. In particular,
the auxiliary tables in Section~\ref{sec:switch} can have
\(2^{\operatorname{poly}(m)}\) entries, so the construction gives no
analogue of the \(2^{O(m)}\) running time in~\cite[Section~6]{BPP}.

\subsection{Prior work}

\paragraph{Arbitrary truth tables.}
For two senders with \(n\) bits each, the protocol of Feige, Kilian
and Naor~\cite{FKN} uses \(O(2^n)\) bits. Beimel, Ishai, Kumaresan and
Kushilevitz~\cite[Theorem~3.6]{BIKK} reduced this to \(O(2^{n/2})\).
Hiwatashi and Eriguchi~\cite[Section~7.3]{HE} give a direct construction
with a smaller leading constant. For \(p\) senders with \(n\) bits each,
Assouline and Liu~\cite{AL} obtain \(O_p(2^{(p-1)n/2})\) for infinitely
many fixed \(p\), including \(2\le p\le20\). The dependence on \(p\)
matters when each sender holds a single bit. In that regime, the
general bound of Beimel,
Kushilevitz and Nissim~\cite[Theorem~4.1]{BKN} was \(O(m^3 2^{m/2})\)
bits. Ball, Podolskii and Prior~\cite[Corollary~31]{BPP} brought the
cost down to \(m^{O(\log m)}\) for arbitrary partitions.

\paragraph{Randomized encodings.}
With one sender per bit, each block of the transcript depends only on
one input bit and the shared tape. This is a \emph{decomposable randomized
encoding} (DRE)~\cite{BHILM}, a notion rooted in the work on randomizing
polynomials of Ishai and Kushilevitz~\cite{IK00,IK02}. Theorem~\ref{thm:main}
also gives the balance and stretch properties of Applebaum, Ishai and
Kushilevitz~\cite[Definitions~4.4 and~4.6]{AIK}. Choose a fair
bit and then sample uniformly from its decoder fiber. The result is
uniform on \(\F^C\), even when \(f\) is constant. Additive
stretch is preserved because \(C-(m+(C-1))=1-m\). Our shared bits are
independent and uniform. Ball, Podolskii and Prior~\cite[Section~2.1
and Remark~14]{BPP} measure randomness by \(\lceil\log|\mathcal R|\rceil\)
for a finite sample space \(\mathcal R\) and use uniform elements of an
odd prime field.

\paragraph{Lower bounds.}
For almost all two-sender tables, Applebaum, Holenstein, Mishra and
Shayevitz~\cite{AHMS} proved a \(3n-O(\log n)\) lower bound on total
communication. A recent technical note by Claude~\cite[Theorem~10.2]{Claude}
raises this to \(4n-O(\log n)\). With one sender per bit, Ball et
al.~\cite{BHILM} proved \(\Omega(m^2/\log m)\) for explicit functions,
including Element Distinctness. Ball and Randolph~\cite[Theorem~1]{BR}
extended the counting argument to \(p\) senders with \(n\) bits each,
giving \(\Omega(p^2n/\log(pn))\) for \(p=\omega(\log n)\). With one sender per bit,
Holmgren and Wu~\cite[Definition~1.2 and Theorem~1.8]{HW} prove
\(m\log K=\Omega(m^2)\) for almost all functions when all messages use a
common alphabet of size \(K\). The same quadratic lower bound holds
for the sum of possibly unequal message lengths~\cite[Proposition~11.4]{Claude}.

\paragraph{Two-server private information retrieval (PIR).}
Here the relevant parameter is the address length \(t\) of a \(2^t\)-bit
database. Counting both queries and replies, Chor, Goldreich, Kushilevitz
and Sudan~\cite{CGKS} gave \(O(2^{t/3})\) bits and Dvir and Gopi~\cite{DG}
obtained \(2^{O(\sqrt{t\log t})}\). Ragavan~\cite[Theorem~1.1]{Rag} and, independently,
Ball, Podolskii and Prior~\cite[Theorem~22]{BPP} achieved
\(2^{O((\log t)^2)}\). Bogner~\cite[Theorem~1]{Bog} reduced the cost to
\(O(t^6(\log t)^4)\). Liu~\cite[Theorem~1]{LiuTime}
also obtains polynomial communication in \(t\), with nearly linear
server time in the database size. In our second use of PIR, the database
is itself indexed by all possible queries of the first protocol. A
time bound in the size of this larger database would still leave open
how to evaluate the PSM in time polynomial in the original table size.

\paragraph{Conditional disclosure of secrets.}
In this related model~\cite{GIKM}, the referee already knows the two
inputs and should learn a secret bit \(s\) when \(f(x_A,x_B)=1\).
Otherwise the messages must hide \(s\). A PSM for \(s\wedge f(x_A,x_B)\)
suffices~\cite[Corollary~32]{BPP}. Bogner and Verduyn Lunel~\cite[Corollary~3]{BVL}
obtained polynomial communication and randomness for perfect disclosure
using many-server PIR. In our setting the referee receives
only the messages. All input pairs giving the same output must induce
identical transcript distributions.

\subsection{From a PIR identity to local messages}

Beimel et al.~\cite[Sections~6.1--6.2]{BIKK} showed how to turn a
decomposable three-server PIR protocol into a two-sender PSM. The
senders supply the third query in pieces, so the referee can compute
that server's answer. A smaller PSM delivers the remaining information
needed for reconstruction. The visible query and the remaining information must
be \emph{jointly} private.

Ball, Podolskii and Prior~\cite[Theorems~11 and~22]{BPP} derived a
two-server PIR protocol from their PSM construction. We start with a
two-server PIR identity and use their approach to privacy. The senders
transmit a uniform prefix \(\tau\) and privately deliver a correction
\(c\)~\cite[Lemma~6 and Section~3.7]{BPP}. The referee evaluates a
public function \(h\) and recovers \(f(x)=h(\tau)+c\). To simulate
\((\tau,c)\) from the output, draw a uniform prefix and set
\(c=f(x)+h(\tau)\) over \(\F\). The challenge is to generate both
parts locally at low cost.

\paragraph{Why a short PIR protocol alone does not suffice.}
Take the truth table of \(f\) as a PIR database and \(x\) as its address.
In Bogner's protocol~\cite[Theorem~1 and Section~4.1]{Bog} the first
query comes from the shared tape. Each sender can form its own rows of
the second query \(s\). Decoding, however, involves products \(b_jg_j(s)\).
The senders know the weight \(b_j\), but evaluating \(g_j\) can require
all of \(s\). Why not give the referee both \(s\) and the weights?
If \(y\) is the random mask, then the first
\(m\) bits of \(s\) are \(x+y\). The weight list includes the
coefficients of \(\sum_i y_i T^i\), which reveal \(y\) and hence \(x\).

\paragraph{Where the polynomial bound comes from.}
In~\cite[Remark~15]{BPP}, both the number of masked products in the
prefix and the number of terms in the correction grow as \(m^{\Theta(\log m)}\).
We control the two costs separately. Section~\ref{sec:switch} applies
PIR a second time with \(s\) as the address. We change the direction
of the switch in~\cite[Section~7]{Bog} so that the senders can form the
new queries locally. Each bit \(b_j\) requires one inner query in our
protocol. Both the number of bits \(b_j\) and the inner query length
are polynomial in \(m\). Their product dominates the communication bound. The correction terms
share a list of polynomial coefficients evaluated at translates of \(s\).
Section~\ref{sec:two} moves all shifts
onto the shared coefficients and reduces the correction to one private
inner product. Section~\ref{sec:many} handles any partition by
interpolation and private lookup. In both cases, for any fixed input, the
first \(C-1\) transcript bits are a permutation of the tape. Together
with the output they determine the last bit.

\section{Model and the two queries}\label{sec:pir}

Write \(x=(x_i)_{0\le i<m}\). Sender \(a\) sees the coordinates in a
fixed set \(I_a\) and the common uniform random tape \(\rho\), independent
of \(x\). All senders and the referee know \(f\). The senders have no
interaction. The ordered tuple of their fixed-length binary messages is
\(\Enc_f(x;\rho)\). We may permute message positions publicly and refer
to selected positions as the prefix. All positions are sent simultaneously.
Perfect correctness means \(\Dec_f(\Enc_f(x;\rho))=f(x)\) on every tape.
Perfect privacy means that a single simulator for \(f\), given only
\(f(x)\), produces exactly the transcript law for every \(x\). This is
privacy against the referee, who has no access to the shared tape.

All algebra is over \(\F\) unless indicated otherwise. All logarithms
are binary. For \(z\in\F^t\) let
\[
 W_z(T)=\sum_{i=0}^{t-1} z_i T^i,\qquad
 \Psi_{t,L}(z)=
  \bigl(\coeff{T}{v} W_z(T)^e\bigr)_{0\le e\le L,\ 0\le v\le tL}.
\]
A zeroth power is one, including at zero. Coefficients outside a
polynomial's range are zero. Put \(N(t,L)=(L+1)(tL+1)\).

We use the following form of Bogner's Theorem~1~\cite{Bog}. The
database is the truth table of \(g\), so \(t\) is the address length.
For each address \(u\), a permutation sends the uniform first query
\(r\) to the second query \(s\). Each server's reply is paired with a
weight list computed from the other query.
Appendix~\ref{app:pir} derives the identity and the bounds.

\begin{lemma}[PIR identity]\label{lem:pir}
For every \(t\ge2\) there are binary row spaces \(\F^{b_t}\), a map
\(\delta_t:\F^t\to\F^{b_t}\), and integers \(L_t=4t\) and
\(D_t=O(t\log^2 t)\). Write
\[
 \Omega_t=\F^t\times(\F^{b_t})^t=\F^{q_t},\qquad
 q_t=t+tb_t=O(t^6\log^4 t).
\]
For \(u\in\F^t\) and \(r=(y,(B_i)_i)\in\Omega_t\), set
\begin{equation}\label{eq:query}
 a=u+y,\qquad
 s=\sigma^{(t)}_u(r)=\bigl(a,(B_i+a_i\delta_t(y))_i\bigr).
\end{equation}
Let \(U_t=\Psi_{t,L_t}\) and \(V_t=\Psi_{t,D_t}\), of respective
lengths \(\ell_t=O(t^3)\) and \(k_t=O(t^3\log^4 t)\). For each
\(g:\F^t\to\F\) there are deterministic maps \(F_g:\Omega_t\to\F^{\ell_t}\)
and \(G_g:\Omega_t\to\F^{k_t}\) satisfying, for every \(u,r\),
\begin{equation}\label{eq:pir}
 g(u)=\ip{U_t(a)}{F_g(r)}+\ip{V_t(y)}{G_g(s)}.
\end{equation}
\end{lemma}

The identity is equation~(2) of~\cite{Bog}. The lists, row translations
and size bounds come from equations~(6), (9) and~(42) there, with the
row labels of Section~4.1.

The head \(\hd(r)\) of a query is its first \(t\) coordinates. Use a
fixed basis within each row, with no mixing across rows or with the head.
For fixed \(u\), \(\sigma^{(t)}_u\) is a permutation. Given \(s\), first
recover \(y=u+\hd(s)\), then undo each row translation. For fixed \(r\),
the \(i\)-th head bit and the entire \(i\)-th row depend only on \(u_i\).
The owner of each resulting coordinate is fixed independently of the tape.
This last property uses \(p_i(a)=a_i\) in~\cite[Section~4.1]{Bog}.

\section{A uniform prefix with a local switch}\label{sec:switch}

Use Lemma~\ref{lem:pir} with \(t=m\), the concatenated input \(x\), and
the public table \(f\). Put \(q=q_m\), \(k=k_m\), and take a uniform
shared \(r\in\Omega_m\). Set
\[
 s=\sigma^{(m)}_x(r),\quad y=\hd(r),\quad a=\hd(s),\quad
 b_j=V_m(y)_j,\quad g_j(w)=G_f(w)_j\quad(1\le j\le k).
\]
With a fixed enumeration of the answer coordinates, each \(g_j\)
is a public table indexed by all \(2^q\) possible queries. Liu uses such
tables to split a server~\cite[Section~3.4]{Liu}. Following
Bogner~\cite[Section~7.1, Eq.~(43)]{Bog}, we use an independent inner
seed for each table.

Apply Lemma~\ref{lem:pir} at length \(q\) to each \(g_j\). Write
\(\pi_s=\sigma^{(q)}_s\), \(A_j=F_{g_j}\), and \(B_j'=G_{g_j}\).
For each \(P\in\Omega_q\) and \(Z=\pi_s(P)\) we have
\begin{equation}\label{eq:inner}
 g_j(s)=
 \ip{U_q(s+\hd(P))}{A_j(P)}
 +\ip{V_q(\hd(P))}{B_j'(Z)},\qquad
 \hd(Z)=s+\hd(P).
\end{equation}
Both levels use the row construction of~\cite[Section~4.1]{Bog}.
We use the identities behind Bogner's Theorem~1 at both levels and
adapt the switch from the proof of his Theorem~2. All operations are
local, without contacting a PIR server.

\paragraph{Why switch forward?}
Bogner's switch~\cite[Eq.~(45)]{Bog} selects the inverse query when
\(b_j=1\). To see how direction affects locality, write an inner seed
as \(P=(u,(D_i)_i)\). Row \(i\) of \(\pi_s^{-1}(P)\) is
\(D_i+u_i\delta_q(s+u)\), which can involve many coordinates of \(s\).
The corresponding row of \(\pi_s(P)\) is
\(D_i+(s_i+u_i)\delta_q(u)\). For fixed \(P\), only \(s_i\) is needed.

\paragraph{Prefix positions.}
Draw fresh independent uniform shared strings
\(P_1,\ldots,P_k\in\Omega_q\). With \(w=(r,P_1,\ldots,P_k)\), form
\begin{equation}\label{eq:prefix}
 Z_j=\begin{cases}
 P_j & b_j=0,\\
 \pi_s(P_j) & b_j=1,
 \end{cases}
 \qquad \tau=\tau_x(w)=(s,Z_1,\ldots,Z_k).
\end{equation}
Every sender knows every \(b_j\). In the active case each head bit and
its row in \(Z_j\) use a single coordinate of \(s\), whose owner was
fixed in~\eqref{eq:query}. In the other case the same owner sends the
corresponding bits of \(P_j\). Thus the lengths and positions are the
same in both cases. The prefix contains no switch bits as extra fields.

\begin{lemma}\label{lem:prefix}
For each \(x\), the map \(w\mapsto\tau_x(w)\) is a permutation on
\(\Omega_m\times\Omega_q^k\), a space of \(B=q+kq_q\) bits.
\end{lemma}
\begin{proof}
Given \(x,\tau\), recover \(r=(\sigma^{(m)}_x)^{-1}(s)\) and compute
\(b_j\) from this \(r\). Recover \(P_j=Z_j\) for \(b_j=0\) and
\(P_j=\pi_s^{-1}(Z_j)\) otherwise. These steps apply to every prefix
and invert~\eqref{eq:prefix} in both directions.
\end{proof}

\paragraph{Public part and correction.}
The referee can evaluate the public function
\begin{equation}\label{eq:h}
 h(\tau)=\sum_{j=1}^k\ip{V_q(s+\hd(Z_j))}{B_j'(Z_j)}.
\end{equation}
Write \(p_j=\hd(P_j)\). Define the secret correction
\begin{equation}\label{eq:c}
 \begin{aligned}
 c(x,w)&=\ip{U_m(a)}{F_f(r)}+\sum_{j=1}^k c_j(s,w),\\
 c_j(s,w)&=
 \begin{cases}
 \ip{V_q(s+p_j)}{B_j'(P_j)}& b_j=0,\\
 \ip{U_q(s+p_j)}{A_j(P_j)}& b_j=1 .
 \end{cases}
 \end{aligned}
\end{equation}
\begin{lemma}\label{lem:c}
For every \(x,w\), \(h(\tau_x(w))+c(x,w)=f(x)\).
\end{lemma}
\begin{proof}
If \(b_j=0\), then \(Z_j=P_j\). Term \(j\) of~\eqref{eq:h} equals
\(c_j\), so their sum vanishes. If \(b_j=1\), then
\(s+\hd(Z_j)=p_j\). Term \(j\) and \(c_j\) now sum to \(g_j(s)\)
by~\eqref{eq:inner}. Their contribution in either case is \(b_jg_j(s)\).
Adding the leading term gives~\eqref{eq:pir} for \(f\).
\end{proof}

This switch moves every answer vector in~\eqref{eq:c} to a shared
seed. Thus no sender has to evaluate \(G_f\) on the assembled query
\(s\). Only the arguments of the weight lists still depend on inputs
held by different senders.

\section{Two senders and exact transcript security}\label{sec:two}

Liu, Vaikuntanathan and Wee~\cite[Section~5.1]{LVW} use closure under
input shifts to construct PSM protocols. Here we need this property
only for the span of the weight functions. An explicit matrix describes
the effect of each shift and lets us add the coefficients before
sending any messages.

\begin{lemma}[Translation of coefficient lists]\label{lem:shift}
For \(p,z\in\F^t\) there is an \(N(t,L)\)-square binary matrix \(T_p\)
such that \(\Psi_{t,L}(z+p)=T_p\Psi_{t,L}(z)\). It depends only on
\(p,t,L\). Consequently a sum of shifted contractions is one contraction, given by
\begin{equation}\label{eq:pool}
 \sum_j\ip{\lambda_j}{\Psi_{t,L}(z+p_j)}
 =\ip{\sum_j T_{p_j}^{\mathsf T}\lambda_j}{\Psi_{t,L}(z)}.
\end{equation}
\end{lemma}
\begin{proof}
The binomial expansion of \((W_z+W_p)^e\) gives the matrix entry
\[
 (T_p)_{(e,v),(i,u)} =
 \binom{e}{i}\coeff{T}{v-u} W_p^{e-i}\quad (0\le i\le e)
\]
and zero for \(i>e\). The binomial coefficient is reduced modulo two.
Every required coefficient of \(W_z^i\) is present since \(i\le L\).
The contraction identity follows by transposition.
\end{proof}

Let \(L_*=\max(L_q,D_q)\). Extend shorter weight lists by using the
larger list and padding their dual vectors by zeros at the additional
\((e,v)\) positions. In~\eqref{eq:c} use \(\lambda_j=B_j'(P_j)\) if
\(b_j=0\), and \(\lambda_j=A_j(P_j)\) otherwise, with this padding.
Equation~\eqref{eq:pool} gives
\begin{equation}\label{eq:two}
 c(x,w)=\ip{F_f(r)}{\Psi_{m,L_m}(a)}
       +\ip{\Lambda(w)}{\Psi_{q,L_*}(s)},\qquad
 \Lambda(w)=\sum_j T_{p_j}^{\mathsf T}\lambda_j .
\end{equation}
Both dual vectors are available to both senders from \(w\). The
aggregation saves a factor of \(k\) in the second list. We still use \(k\)
independent seeds in the prefix. The permutation in Lemma~\ref{lem:prefix}
acts on all \(k\) of them.

For either term \(\ip{\lambda}{\Psi_{t,L}(z)}\) in~\eqref{eq:two},
let \(z_A,z_B\) retain the coordinates owned by Alice and Bob,
respectively, setting all other coordinates to zero. Then \(z=z_A+z_B\).
A second use of Lemma~\ref{lem:shift} gives
\[
 \ip{\lambda}{\Psi_{t,L}(z)}
   =\ip{\Psi_{t,L}(z_A)}{T_{z_B}^{\mathsf T}\lambda}.
\]
Hence \(c(x,w)=\ip{X}{Y}\), where Alice computes \(X=X(x_A,w)\) and
Bob computes \(Y=Y(x_B,w)\) by concatenating their two respective
vectors. The length of each vector is
\begin{equation}\label{eq:d}
 d=\ell_m+N(q,L_*)=\ell_m+\max(\ell_q,k_q).
\end{equation}
No prefix bit sent by another party is needed for these computations.

\paragraph{Private inner product.}
Liu, Vaikuntanathan and Wee~\cite[Fig.~6 and Corollary~3]{LVW} give
an inner-product protocol with \(d+1\) field elements per sender.
For a different proof see~\cite[Lemma~3]{AHMS}. Hiwatashi and
Eriguchi~\cite[Section~6.3]{HE} treat an augmented inner product with
an additive offset from each sender. We use the two-party case of Assouline
and Liu~\cite[Appendix~B.1]{AL} over \(\F\), setting their extra
summand to zero. With their masks \((a,b,c)\) written as \((R,S,e)\),
the messages are exactly~\eqref{eq:ip} below.

Take mutually independent uniform \(R,S\in\F^d\) and \(e\in\F\), fresh
even conditioned on \(w\). In addition to their assigned prefix positions,
Alice and Bob send, respectively,
\begin{equation}\label{eq:ip}
 (u,\alpha)=(X+R,\ip{X}{S}+e),\qquad
 (v,\beta)=(Y+S,\ip{R}{Y+S}+e).
\end{equation}
In the public order \((\tau,u,v,\alpha,\beta)\) the decoder is
\begin{equation}\label{eq:dec}
 \Dec_f(\tau,u,v,\alpha,\beta)=h(\tau)+\ip{u}{v}+\alpha+\beta .
\end{equation}
Bilinearity shows \(\ip{u}{v}+\alpha+\beta=\ip{X}{Y}\).
Lemma~\ref{lem:c} proves correctness on every tape.

We now analyze these messages together with \(\tau\). Uniformity of
the prefix alone would leave open how conditioning on it changes the
shared seed \(w\). The following count includes that dependence.

\begin{proposition}[Exact transcript formula]\label{prop:sim}
Let \(C=B+2d+2\). For every fixed input \(x\) and every
\(M\in\F^C\),
\begin{equation}\label{eq:law}
 \Pr_\rho[\Enc_f(x;\rho)=M]
     =2^{-(C-1)}\,\mathbf 1\{\Dec_f(M)=f(x)\}.
\end{equation}
\end{proposition}
\begin{proof}
Fix \(x\). The random tape consists of \(w,R,S,e\).
For an arbitrary choice of the first \(C-1\) positions
\((\tau,u,v,\alpha)\), use Lemma~\ref{lem:prefix} to recover \(w\)
from \(x,\tau\). This fixes \(X,Y\). The unique remaining coins are
\[
 R=u+X,\qquad S=v+Y,\qquad e=\alpha+\ip{X}{S}.
\]
Substitution recovers all prescribed positions. Correctness forces the
last bit to be \(\beta=f(x)+h(\tau)+\ip{u}{v}+\alpha\). Thus the first
\(C-1\) positions are a permutation of the random tape. A complete
transcript with the wrong decoder output has no preimage, and every
other transcript has one. This proves~\eqref{eq:law}.
\end{proof}

\paragraph{Simulator.}
On input \(b\in\F\), sample \(\tau,u,v,\alpha\) as independent uniform
strings of the indicated lengths. Set \(\beta=b+h(\tau)+\ip{u}{v}+\alpha\)
and return the tuple in the original sender order. The inverse used
in the proof needs \(x\), but the simulator never inverts the prefix.
In particular, the proof allows the conditional law of the secret seed
given the prefix to depend on \(x\). Equation~\eqref{eq:law} includes
constant functions and gives perfect privacy of the entire transcript.

\section{An arbitrary partition of the input}\label{sec:many}

The prefix and both shared vectors in~\eqref{eq:two} work for any
partition, even one sender per bit. We give a different protocol for
the scalar correction. It also gives the exact law~\eqref{eq:law}.

\paragraph{Private lookup.}
The protocol below specializes the group lookup of Ball, Podolskii
and Prior~\cite[Lemma~4]{BPP} to binary outputs. The telescoping tables
and their inversion already appear in the protocol for symmetric
functions in~\cite[proof of Theorem~36]{BCKPP}. As noted in~\cite[Section~2.2]{BPP},
related protocols go back to~\cite{Kil,FKN,IK}. We record the inverse
on the random tape for use in the joint privacy proof.

\begin{lemma}[Binary private lookup]\label{lem:lookup}
Let \(E\) be a binary extension field of size \(Q=2^\nu\). Senders share
a table \(b:E\to\F\), with sender \(i\) holding \(y_i\in E\).
For every fixed table and inputs, \(b(\sum_i y_i)\) can be delivered
with \(p\nu+(p-1)Q+1\) bits. All but one designated message bit
are a permutation of an equally long fresh random tape. The last bit
is determined by the delivered value and the other positions.
\end{lemma}
\begin{proof}
Take independent uniform \(a_i\in E\) for \(1\le i\le p\) and independent
uniform tables \(R_1,\ldots,R_{p-1}:E\to\F\).
Set \(R_p(z)=b(z+\sum_i a_i)\). Sender \(i\) sends \(c_i=y_i+a_i\).
Sender 1 also sends \(R_1(c_1)\). Each sender \(i\ge2\) additionally
sends the whole table
\[
 Q_i(z)=R_i(z)+R_{i-1}(z+c_i).
\]
At \(s_i=\sum_{j\le i}c_j\), the sum \(R_1(c_1)+\sum_{i=2}^p Q_i(s_i)\)
telescopes to \(R_p(s_p)=b(\sum_i y_i)\).
For fixed \(y_i,b\), arbitrary \(c_i\) determine all \(a_i\), hence \(R_p\).
Arbitrary \(Q_p,\ldots,Q_2\) then recover \(R_{p-1},\ldots,R_1\)
successively. This proves the permutation claim with \(R_1(c_1)\)
as the designated bit, also when \(p=1\).
\end{proof}

\paragraph{Converting a list to lookups.}
We implement each term \(\ip{\lambda}{\Psi_{t,L}(z)}\)
in~\eqref{eq:two} using \(J=tL+1\) lookups. There are \(H=(mL_m+1)+(qL_*+1)\) lookups in total.
Take \(\nu=1+\lfloor\log H\rfloor\) and \(Q=2^\nu\), so
\(H<Q\le 2H\). For each term choose \(J\) distinct points
\(\xi_1,\ldots,\xi_J\in E=\mathbb F_Q\).

Let \(l_i(T)\) be the corresponding Lagrange polynomials. Fix a
binary linear functional \(\eta:E\to\F\) with \(\eta(1)=1\).
Define shared tables \(b_i:E\to\F\) by
\[
 b_i(u)=\eta\left(\sum_{e=0}^L\sum_{v=0}^{tL}
       \lambda_{e,v}\bigl(\coeff{T}{v} l_i(T)\bigr)u^e\right).
\]
For \(e\le L\), the degree of \(W_z^e\) is at most \(tL\). Interpolation
therefore gives
\[
 \ip{\lambda}{\Psi_{t,L}(z)}=\sum_{i=1}^J b_i(W_z(\xi_i)).
\]
Indeed the unprojected sum equals the required binary element of \(E\).
Each argument \(W_z(\xi_i)\) is the sum of local field elements obtained
by retaining only the sender's own coordinates of \(z\).

\paragraph{Hiding all intermediate values.}
Following the zero-sum masking step in~\cite[Fig.~2]{BPP}, we hide
all lookup values except their sum. It is essential to use one family
of pads across \emph{both} terms of~\eqref{eq:two}. Separate families
would reveal the sum for each term. Index all lookups by \(i=1,\ldots,H\).
Write \(w_i^*\) for their unpadded output bits, so \(\sum_i w_i^*=c(x,w)\).
Independently of \(w\), draw \(H-1\) independent uniform bits
\(\kappa_1,\ldots,\kappa_{H-1}\) and set
\(\kappa_H=\sum_{i<H}\kappa_i\).
Apply Lemma~\ref{lem:lookup} with independent fresh tapes to the tables
\(b_i+\kappa_i\), where a bit is added to all entries of its table.
The referee decodes their values, sums them, and adds \(h(\tau)\).
The pads cancel, which proves correctness.

\paragraph{Full transcript law.}
Fix \(x\) and prescribe every position except the designated bit
of lookup \(H\). The prefix recovers \(w\), fixing all unpadded tables,
arguments and \(w_i^*\). Decode each of the first \(H-1\) prescribed
lookup transcripts. Its output plus \(w_i^*\) uniquely determines
\(\kappa_i\). Thus the last pad is also fixed. Lemma~\ref{lem:lookup}
now recovers each fresh tape from the nondesignated positions. With
these tapes the first \(H-1\) designated bits agree by correctness
of lookup, and the remaining bit is forced by the desired final output.
We have again constructed a two-sided inverse for the first \(C-1\)
positions. The simulator samples all of these positions uniformly and
solves the last bit from the final decoding equation. It requires no
secret table or argument. This proves~\eqref{eq:law} for this protocol.

\paragraph{Accounting and proof of Theorem~\ref{thm:main}.}
Write \(q=q_m=O(m^6\log^4m)\) and \(k=k_m=O(m^3\log^4m)\). Then
\begin{align*}
 q_q &=O(q^6\log^4 q)=O(m^{36}\log^{28}m),\\
 B &=q+kq_q=O(m^{39}\log^{32}m),\\
 d &=O(m^3+q^3\log^4 q)=O(m^{18}\log^{16}m).
\end{align*}
Here \(q_q\) means the query length at address length \(q\). For two
senders the correction costs \(2d+2\) bits. For any partition the two
lists together cost \(H(p\nu+(p-1)Q+1)=O(pH^2)\) bits. Since
\(H=O(m^2+q^2\log^2 q)\) and \(p\le m\), this is
\(O(m^{25}\log^{20}m)\) bits.
The prefix dominates both estimates. For \(H\) lookups the fresh
lookup tapes save one bit per lookup relative to communication, and
the pads cost \(H-1\) bits. Including the prefix gives exactly \(C-1\)
random bits in either construction. Each decoder adds the final
designated bit with coefficient one. This proves both fiber sizes,
even for unattained outputs, and completes the proof.
\hfill\(\square\)

\appendix
\section{Deriving the PIR interface}\label{app:pir}

This appendix proves Lemma~\ref{lem:pir}. The mask space, cancellation
and majority argument are due to Bogner~\cite[Sections 2--6]{Bog}.
We supply the details for the precise parameters and row convention
used here. The argument allows arbitrary answer evaluation time and permits
several corrections to use the same row.

\subsection{Rows and a closure property}

We follow the row construction and closure argument
of~\cite[Sections~2.1--2.4]{Bog}. Fix \(t\ge2\), write \(L=4t\), and
let \(D\) be a positive integer
specified below. Use indeterminates \(T,Z\), and abbreviate \(W=W_a(T)\)
and \(U_z=W_z(Z)\) in this appendix only. Take \(b=t+1\) and let
\(M\) be the least power of two strictly larger than \(2tD\).
For \(0\le e<M\) split \(U_z^e\) into blocks
\[
 U_z^e=\sum_{j=0}^{M} Z^{bj}P_{e,j}(z),\qquad
 \deg P_{e,j}(z)<b .
\]
There are enough blocks since \(\deg U_z^e\le(t-1)e\).
Make a column \(v_z\) containing \(1,z\) and the coefficients of
\(P_{e,j}(z)\) and \(U_z P_{e,j}(z)\) for every pair, through degrees
\(t\) and \(2t\), respectively. Put
\[
 \mathcal B=\operatorname{span}_{\F}\{v_z+v_0:z\in\F^t\},\qquad
 b_t=\dim\mathcal B,\qquad \delta_t(y)=v_y+v_0
\]
in a fixed basis of \(\mathcal B\). With query~\eqref{eq:query}, the
first server knows \(y,B_i\). The second knows \(a\) and can add
\(a_i v_0\) to each received row to obtain \(C_i=B_i+a_i v_y\).
In particular, writing \(B_{i,h}\) for raw coordinate \(h\) of row
\(i\), we have \(C_{i,h}=B_{i,h}+a_i y_h\).

Let \(P_{e,j}[v],Q_{e,j}[v]\) be the polynomial projections reading
the two blocks from an arbitrary ambient vector \(v\). Set
\[
 S_{e,j}(y,v)=Q_{e,j}[v]+U_y P_{e,j}[v].
\]
This polynomial has degree at most \(2t\) and vanishes on \(v_y\).
Thus it gives the same value on \(B_i\) and \(C_i\).
If \(H\) is a product of \(d_0\le D\) such factors on any rows, then
the first server knows \(H\) and the second can express it as
\(\sum_{\nu=0}^{d_0} H_\nu(Z)U_y^\nu\) with known \(H_\nu\),
by expanding formally in place of \(U_y\). The empty product is one.
For any bit \(I(s)\) computed by the second server,
\begin{equation}\label{eq:charge}
 I(s)\coeff{Z}{c}H
 =\sum_{\nu=0}^{d_0}\sum_{v=0}^{tD}
    \bigl(\coeff{Z}{v}U_y^\nu\bigr)
    \bigl(I(s)\coeff{Z}{c-v}H_\nu\bigr).
\end{equation}
The second parenthesis can be accumulated in position \((\nu,v)\) of
the second answer vector. Its weight is the first parenthesis.

We also need to absorb a raw mask bit into \(H\). For \(v\in\mathcal B\)
with raw coordinates \(v_h\),
\begin{equation}\label{eq:telescope}
 \sum_{e=0}^{M-1}\sum_{j=0}^{M} U_y^{M-1-e} Z^{bj} S_{e,j}(y,v)
 =\sum_{h=0}^{t-1}v_h Z^{Mh}.
\end{equation}
Indeed, on an ambient column \(v_z\) the left side telescopes to
\(U_z^M+U_y^M=\sum_h(z_h+y_h)Z^{Mh}\), using Frobenius.
Adding the expression for \(v_0\) cancels the \(y_h\) terms. Linearity
proves the identity on the span. If \(d_0<D\), multiply by \(H\) and
extract the coefficient of \(Z^{Mh+c}\), \(0\le c<M\). The right side
gives \(v_h\coeff{Z}{c}H\) since \(\deg H<M\). On the left, expanding
the power of \(U_y\) gives a sum of coefficients of \(H S_{e,j}(y,v)\)
times bits depending on \(y\) alone. Each new product still has degree
at most \(2tD<M\). This operation absorbs one raw bit at the cost of
one factor and can be iterated with repeated rows.

\subsection{Cancelling a single factor}

We use the cancellation identity of~\cite[Section~3.2]{Bog} with
the power-of-two steps of~\cite[Sections~4.1--4.2]{Bog}.
Call \(A=\coeff{T}{v}W^E\) a factor of power \(E\).
For an arbitrary function \(\phi\) of \(y\), we describe a linear map
\(\phi\mapsto I_A[\phi](s)\) available to the second server with
\begin{equation}\label{eq:cancel}
 I_A[\phi](s)= A\phi(y)+D_A[\phi](a,r),\qquad D_A[1]=0 .
\end{equation}
For a squarefree monomial of degree \(l\), each term of the correction
is a function of \(y\) times at most \(l\) raw mask bits times a single
factor of power at most \(\lfloor(E+l)/2\rfloor\).
The assertion extends linearly in the squarefree monomial basis.
Indeed, the point indicators are products of bits and their complements,
so the \(2^t\) squarefree monomials span the \(2^t\)-dimensional
function space.

To see this, let \(X_{h,0}=y_h,\ Y_{h,0}=0\), and for positive powers
of two \(p\) take
\[
 X_{h,p}=\sum_i B_{i,h}T^{pi},\qquad
 Y_{h,p}=\sum_i C_{i,h}T^{pi}.
\]
For every allowed \(p\), including zero, \(Y_{h,p}=X_{h,p}+y_h W^p\).
Set \(\delta=1\) at \(p=0\), and \(\delta=p\) otherwise. The polynomial
\(K=W^\delta X_{h,p}+X_{h,p+\delta}\) is known to the second server
by replacing both \(X\)'s by \(Y\)'s. To process \(W^e X_{h,p}P\),
where \(P\) is the product of the other \(l-1\) bits, start at \(e=E,p=0\).
For \(e\ge\delta\), use
\[
 W^e X_{h,p}P
 =K\,W^{e-\delta}P+W^{e-\delta}X_{h,p+\delta}P.
\]
Recurse in the first branch on the remaining bits starting at \(p=0\),
and in the second on the same bit with its new \(p\). If there are
no bits, the second server keeps the entire power of \(W\). If bits
remain and \(e<\delta\), put the entire term in the correction.
On the portion kept by the server use the \(Y\) expression for \(K\).
On corrections distribute its \(X\) expression.

Every correction before coefficient extraction has explicit power of
\(W\) at most \((e+p+l)/2\). In the stopping case \(e\le p\).
The second branch preserves \(e+p\). The first branch gives at most
\((e-\delta+l-1)/2+\delta\le(e+p+l)/2\). This is induction on \(e\).
The first branch accounts for at most one \(X\) per removed bit,
and advancing a bit introduces no extra \(X\). Each coefficient of a
positive-index \(X\) is zero or a raw mask bit. Taking the desired
coefficient proves~\eqref{eq:cancel}. The constant monomial has no
correction.

\subsection{Combining many factors}

Following~\cite[Section~4.3]{Bog}, call a factor low if \(E\le L\)
and high otherwise. Take \(Q\) the least
power of two exceeding \(tL\), \(E_*=L(1+Q)\), and
\(J=1+\lfloor\log E_*\rfloor\). Two low factors combine into one of
power at most \(E_*\), since
\[
 (\coeff{T}{v}W^E)(\coeff{T}{u}W^{E'})
   =\coeff{T}{v+Qu}W^{E+QE'}
       \quad(0\le v<Q,\ \deg W^E<Q).
\]
This follows by writing \(W^{QE'}=W(T^Q)^{E'}\).
Zero terms can be discarded. For a high factor,
\eqref{eq:cancel} leaves power \(E'\) with \(E'-t\le(E-t)/2\).
The same upper limit \(E_*\) holds throughout.

The binary construction of~\cite[Appendix~A]{BPP} uses decoding
to cancel terms with few errors. Bogner~\cite[Sections~5.1--5.3]{Bog}
applies this idea to repeated words. We recall his interpolation argument.
For \(g\ge1\), any Boolean function \(\phi\) of a \(t\)-bit word has a
multilinear polynomial \(P\) in \(g\) words of degree at most \(t+g-1\)
that equals \(\phi(y)\) whenever strictly more than half of the words
equal \(y\). It suffices to treat a squarefree monomial. For its first
bit, write the majority function of the current bits \(z_1,\ldots,z_j\)
(with arbitrary tie value) in the following basis. For each subset,
put its indices into disjoint ordered pairs, with at most one unpaired
index. Multiply \(z_i(1+z_{i'})\) over the pairs and include the unpaired
bit if present. The subset monomial is the unique monomial of largest
degree, so these products form a basis by triangularity. In each term,
discard the paired words and multiply by the recursively decoded
remaining monomial on the survivors. Take zero when no words survive
and one for an empty monomial with survivors. A nonzero term certifies
a disagreement in each discarded pair. A strict majority therefore
survives and induction gives correctness. Each nonzero branch spends
at most \(g-1\) paired positions and at most one unpaired bit per
monomial position. Multilinearization does not increase this bound.

Expand \(g_0(a+y)\) for the target table \(g_0\) in squarefree monomials
of \(a\) with coefficients depending on \(y\). Maintain terms of the form
\begin{equation}\label{eq:invariant}
 \left(\prod_{\nu=1}^l A_\nu\right)\phi(y)\coeff{Z}{c}H,\qquad l\le t.
\end{equation}
Initially factors are single coefficients of \(W\) and \(H=1,c=0\).
Group high factors individually and low factors in pairs, setting aside
at most one leftover low factor. If there are no groups, the first
server can charge the term to \(U_t(a)\), using the constant entry
when needed. Otherwise write \(A'_j\) for each group's factor after
pairing, and \(g\) for the number of groups. At fixed queries apply
\(\bigotimes_{j=1}^g I_{A'_j}\) to the majority polynomial for \(\phi\).
The operation means applying each linear functional to its own word
in a product of monomials, multiplying, then summing linearly. The
result is a bit computable from \(s\).

Expand each functional as \(A'_j\operatorname{ev}_y+D_{A'_j}\).
The term with no corrections is \(\phi(y)\prod_j A'_j\). A nonempty
set \(S\) of fewer than \(g/2\) corrections contributes zero. Indeed,
evaluating the other words at \(y\) leaves a constant function on
the words in \(S\), killed by \(D_{A'_j}[1]=0\). Hence the original
term is the second server's bit plus the contributions with
\(2|S|\ge g\), all multiplied by the leftover factor if present and
by \(\coeff{Z}{c}H\). The second server knows the leftover factor and
uses~\eqref{eq:charge}.

For each remaining contribution, expand the majority polynomial into
monomials. The total number of new raw mask bits is at most its degree,
which is at most \(t+g-1\le2t\). Use~\eqref{eq:telescope} once per bit
to absorb them and put the \(y\)-only factors in the next \(\phi\).
On the groups in \(S\) keep the single correction factor. Outside \(S\)
keep the original factors, splitting paired ones back apart. This
restores~\eqref{eq:invariant} and never increases \(l\).

\subsection{Termination and sizes}

We use the potential function of~\cite[Section~6.1]{Bog}.
Give each low factor weight \(2J\), and each high factor of power \(E\)
weight \(2J+1+\lfloor\log(E-t)\rfloor\), at most \(3J\). A selected
low pair replaces weight \(4J\) by at most \(3J\). A selected high
factor loses at least one unit by the halving bound. In a nonterminal
step \(l\le2g+1\le3g\). Thus total weight \(w\) drops by at least
\(g/2\ge l/6\ge w/(18J)\) on each continuing branch.
Initially \(w\le3Jt<2^{4J}\), and every \(18J\) steps reduce weight
by a factor of at least two. Accordingly \(R=72J^2\) steps suffice,
and \(D=2tR=O(t\log^2 t)\) bounds the number of factors of \(H\)
at every intermediate stage.

Each expansion is a finite identity on all queries. Its formal terms
can be fixed from the table in advance, so each server accumulates
only functions of its own query. Summing the two answer lists gives
\eqref{eq:pir}. Finally,
\[
 b_t\le 1+t+M(M+1)(3t+2)=O(t^3D^2),\qquad q_t=t+tb_t.
\]
The list sizes are \(N(t,L)\) and \(N(t,D)\). This proves all assertions
of Lemma~\ref{lem:pir}.\hfill\(\square\)

\pdfbookmark[1]{Verification and provenance}{verification}
\section*{Verification and provenance}
\paragraph{What Lean checks.}
The supplement proves Theorem~\ref{thm:main} as
\texttt{Joint.Multi.bitStrings} and the two-sender result for equal
input lengths as \texttt{Joint.Two.equalInputs}. Both statements
quantify over local encoders, a decoder and an output-only simulator
on bit strings. They give the communication and tape lengths, count
the tapes producing each transcript, and prove that both decoder
fibers have size \(2^{C-1}\). The proofs use classical choice for
fixed protocol data and place no time bound on local computations.

The Lean~4.36.0 development with Mathlib imports
\href{https://github.com/kevinbogner/polylog-PIR/tree/a4e11c777b0b923f74f04cea716b862d807f036f}{Bogner's PIR formalization}
at commit \texttt{a4e11c777b0b}. It derives the needed properties
of both query levels from the concrete construction. It checks the
scalar translation and pooling identities, locality, interpolation,
joint padding and bit counts. The proof establishes the existence of
suitable dual coefficients without fixing a matrix implementation.
Appendix~\ref{app:pir} presents a separate derivation of the PIR interface.

\paragraph{Reproduction.}
From the unpacked source, run \texttt{python3 -B anc/check.py} with
Git and elan installed. The script fetches and checks the pinned PIR
files, builds both developments and replays their declarations over
Lean and Mathlib. The run in \texttt{anc/verification.log} replayed
887 theorems across 33 modules. Both main statements use only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
For finite tests of the reduction run \texttt{python3 -B anc/verify.py}.

\paragraph{Contributions.}
Luojian Wei posed the problem, specified the model and suggested
investigating reuse of a common input. Wei reviewed the statements
of the two main Lean theorems for agreement with the intended model.
This is the scope of the human review. OpenAI Codex (GPT-6)
discovered the polynomial-size PSM construction,
developed the proofs, searched the literature, drafted the manuscript
and implemented and ran the PSM checks. The text is primarily AI-generated.
The reduction combines Bogner's PIR identity~\cite{Bog} with the
uniform prefix and private correction of~\cite{BPP}. The private
inner product follows~\cite[Appendix~B.1]{AL} and the lookup
follows~\cite{BCKPP,BPP}.

\begingroup
\pdfbookmark[1]{References}{references}
\small
\interlinepenalty=10000

\endgroup
\end{document}